\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[width=155mm,height=234mm,headheight=14pt,headsep=15pt]{geometry}
\usepackage{xcolor}
\definecolor{inklink}{RGB}{24,65,101}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  pdfauthor={},pdftitle={Martingale approximation and Fourier multipliers on spectral Cantor measures},
  pdfsubject={Harmonic analysis on spectral measures}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\HH}{\mathcal H}
\newcommand{\one}{\mathbf 1}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\cV}{\mathcal V}
\newcommand{\cG}{\mathcal G}
\newcommand{\wk}{1,\infty}
\newcommand{\dd}{\,d}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\title[Martingale approximation and Fourier multipliers]{Martingale approximation and Fourier multipliers\\ on spectral Cantor measures}
\date{}

\begin{document}
\begin{abstract}
We compare Fourier projections on two-digit Cantor measures with conditional
expectations on the spatial cylinders. For every even base \(q\geq4\), the
frequency digit at each level may be any odd integer of modulus less than
\(q-1\). We prove a square function estimate for the difference of the two
projections in \(L^p\), \(1<p<\infty\), and at the weak \(L^1\) endpoint.
The proof uses a weighted recursion for the absolute Dirichlet kernels
that gives exponential decay outside cylinders. We deduce a
Littlewood--Paley equivalence and a multiplier theorem for symbols
with scaled H\"older regularity of order greater than \(\frac{\log 2}{\log q}\)
on each frequency block. The symbols may jump between blocks. For level sums and smooth spectral means we
obtain \(r\)-variation estimates for \(r>2\), including weak type \((1,1)\).
A continuous function with infinite \(2\)-variation almost everywhere
shows that the range \(r>2\) is sharp.
\end{abstract}
\maketitle

\section{Introduction and main results}\label{sec:intro}

On the quarter Cantor set there are two natural ways to approximate a
function at scale \(4^{-n}\). One can average it on the cylinder specified
by the first \(n\) spatial digits, or retain the \(2^n\) exponentials
specified by the first \(n\) frequency digits. The first procedure gives
a martingale. The second gives an orthogonal expansion whose kernels
oscillate even inside a single cylinder. We ask how far the two
approximations can differ over all scales. Our main result bounds the
square sum of their errors. This comparison allows us to transfer
estimates for martingales to Fourier expansions on a family of singular
measures.

\subsection{The measure and the projections}
Let \(q\geq4\) be an even integer. Write \(\mu=\mu_{q,\{0,\frac{q}{2}\}}\) for the law of
\begin{equation}\label{eq:coding}
 \Pi(\omega)=\frac{q}{2}\sum_{j=1}^\infty \omega_j q^{-j},
 \qquad \omega_j\in\{0,1\},
\end{equation}
where the digits are independent and each value has probability
\(\frac12\). The map \(\Pi\) is one-to-one, and its image is the compact set
\(K=\operatorname{supp}\mu\). Let \(I_n(x)\) be the cylinder of points of
\(K\) that agree with \(x\) in the first \(n\) digits. Thus
\[
 \mu(I_n(x))=2^{-n},\qquad
 \operatorname{diam} I_n(x)=\frac{q}{2(q-1)}q^{-n}.
\]
Write \(\F_n\) for the \(\sigma\)-algebra generated by these cylinders and put
\[
 \E_n f(x)=\E_\mu(f\mid\F_n)(x)
          =2^n\int_{I_n(x)} f(y)\dd\mu(y),\qquad n\geq0.
\]
We use \(I_0(x)=K\).

Throughout the paper \((b_j)_{j\geq1}\) is a sequence of integers satisfying
\begin{equation}\label{eq:digits}
 b_j\ \text{is odd},\qquad 1\leq |b_j|\leq q-3\qquad(j\geq1).
\end{equation}
Define \(\Lambda_0=\{0\}\) and
\begin{equation}\label{eq:spectrum}
 \Lambda_n=\biggl\{\sum_{j=1}^n b_jq^{j-1}\eps_j:
                       \eps_j\in\{0,1\}\biggr\},
 \qquad \Lambda=\bigcup_{n\geq0}\Lambda_n .
\end{equation}
For \(q=4\) and \(b_j=1\) this is the canonical quarter Cantor spectrum.
Condition \eqref{eq:digits} allows independent changes of sign and, for
\(q\geq6\), changes of magnitude. We write
\[
 e_\lambda(x)=e^{2\pi i\lambda x},\qquad
 \widehat f_\mu(\lambda)=\int_K f(x)\overline{e_\lambda(x)}\dd\mu(x),
 \qquad S_nf=\sum_{\lambda\in\Lambda_n}\widehat f_\mu(\lambda)e_\lambda .
\]
In particular, \(S_0=\E_0\). The term \emph{level sum} always refers to
the entire set \(\Lambda_n\). We do not make a choice of ordering inside
a level.

\subsection{Background}
Jorgensen and Pedersen \cite{JP} established the exponential basis for
the quarter Cantor measure. Strichartz \cite{Str00,Str06} developed the
theory of mock Fourier series and investigated norm, uniform and
pointwise convergence of level sums. Fu, Tang and Wen \cite{FTW} studied
generalized Bernoulli convolutions. Tang and Wu \cite{TW} proved the
weak type \((1,1)\) maximal estimate for the canonical quarter Cantor
system. Ai, Jiang and Lei \cite{AJL} treated signed and scaled spectra,
including heat and Poisson summation, by estimates on digit mismatches.
The choice of spectrum is important. Divergence phenomena were studied
by Dutkay, Han and Sun \cite{DHS} and by Pan and Ai \cite{PA}.
For instance, on multiplying the canonical quarter Cantor spectrum
by \(17\), the resulting level sums can diverge on a set of positive
measure for an integrable function \cite[Corollary~1.2]{PA}.

Our point of departure is the comparison of operators at matching
spatial and frequency scales. The use of martingale approximations and
the separation of variations into long and short scales have precedents
in Euclidean harmonic analysis, in particular in the work of Jones,
Seeger and Wright \cite{JSW}. Here a central difficulty is to control the
integral of the absolute Fourier kernel away from a cylinder. We retain
the cosine factor at every matching digit and construct a weight that
contracts under the two possible continuations of a digit string. This
gives the spatial localization needed for the comparison. A second
argument, based on fixing high frequency digits, extends the estimates
to symbols on the discrete spectrum.

\subsection{The comparison theorem}
All function spaces below are taken with respect to \(\mu\), unless
another measure is displayed. We use
\(\norm{g}_{\wk}=\sup_{u>0}u\,\mu\{|g|>u\}\).
In inequalities, \(C\) may change from line to line. Constants may
depend on \(q\) and the displayed exponents, and are independent of
the particular sequence in \eqref{eq:digits}.

\begin{theorem}[Martingale comparison]\label{thm:comparison}
The system \(\{e_\lambda:\lambda\in\Lambda\}\) is an orthonormal basis
of \(L^2(\mu)\). The comparison square function
\[
 \cD f=\biggl(\sum_{n=0}^\infty |S_nf-\E_nf|^2\biggr)^{\frac12}
\]
satisfies
\begin{equation}\label{eq:main}
 \norm{\cD f}_p\leq C_{p,q}\norm{f}_p\quad(1<p<\infty),
 \qquad
 \norm{\cD f}_{\wk}\leq C_q\norm{f}_1 .
\end{equation}
\end{theorem}

In particular, for every \(f\in L^1\), the errors
\(S_nf(x)-\E_nf(x)\) are square summable for almost every \(x\).
Even in \(L^2\), convergence of each of the two approximations to \(f\)
alone gives no such estimate. We obtain \eqref{eq:main} by proving
geometric decay as the frequency level moves away from the level of a
martingale difference.

\subsection{Frequency blocks and multipliers}
For \(j\geq0\) put
\[
 B_j=\Lambda_{j+1}\setminus\Lambda_j=b_{j+1}q^j+\Lambda_j,
 \qquad P_j=S_{j+1}-S_j,\qquad s_q=\frac{\log 2}{\log q}.
\]
For \(0<\alpha\leq1\) and a scalar symbol \(m\) on \(\Lambda\) write
\begin{equation}\label{eq:symnorm}
 \cA_\alpha(m)=\sup_{\lambda\in\Lambda}|m(\lambda)|
 +\sup_{j\geq0}\ \sup_{\substack{\lambda,\lambda'\in B_j\\
                                   \lambda\ne\lambda'}}
 \frac{q^{j\alpha}|m(\lambda)-m(\lambda')|}{|\lambda-\lambda'|^\alpha}.
\end{equation}
An empty supremum in the second term is zero. This condition permits
arbitrary jumps between different blocks.

\begin{theorem}[Littlewood--Paley and multiplier estimates]\label{thm:lp}
For \(1<p<\infty\),
\begin{equation}\label{eq:lp}
 \norm{f}_p\asymp_{p,q}
 \biggl\|\biggl(|S_0f|^2+\sum_{j\geq0}|P_jf|^2\biggr)^{\frac12}\biggr\|_p .
\end{equation}
The square function on the right is of weak type \((1,1)\).
If \(s_q<\alpha\leq1\) and \(\cA_\alpha(m)<\infty\), the multiplier
\[
 M_m f=\sum_{\lambda\in\Lambda}
             m(\lambda)\widehat f_\mu(\lambda)e_\lambda
\]
initially defined on finite exponential sums extends to an operator
satisfying
\begin{equation}\label{eq:mult}
 \norm{M_m f}_p\leq C_{p,q,\alpha}\cA_\alpha(m)\norm{f}_p,\qquad
 \norm{M_m f}_{\wk}\leq C_{q,\alpha}\cA_\alpha(m)\norm{f}_1 .
\end{equation}
\end{theorem}

In particular, every bounded choice of coefficients on the blocks
defines a bounded multiplier on \(L^p\), \(1<p<\infty\). We prove the
multiplier assertion for symbols taking values in a Hilbert space as well. This
extension will be used to treat a continuous family of means.

\subsection{Variation and smooth summation}
For a scalar family \((a_t)_{t\in J}\) on an ordered set we use the
variation seminorm
\begin{equation}\label{eq:var}
 V^r(a_t:t\in J)=
 \sup_{t_0<\cdots<t_L\ \mathrm{in}\ J}
 \biggl(\sum_{\ell=1}^L |a_{t_\ell}-a_{t_{\ell-1}}|^r\biggr)^{\frac1r}.
\end{equation}
The supremum runs over all finite increasing strings.
Let \(\varphi\) be continuous on \([0,\infty)\), twice continuously
differentiable on \((0,\infty)\), with \(\varphi(0)=1\). We assume that
for some \(\delta>0\) and \(A\geq1\),
\begin{equation}\label{eq:profile}
\begin{aligned}
 |\varphi(u)-1|+u|\varphi'(u)|+u^2|\varphi''(u)|
     &\leq A u^\delta &&(0<u\leq1),\\
 |\varphi(u)|+u|\varphi'(u)|+u^2|\varphi''(u)|
     &\leq A u^{-1} &&(u\geq1).
\end{aligned}
\end{equation}
Define
\[
 T_t^\varphi f=\sum_{\lambda\in\Lambda}
       \varphi(t|\lambda|)\widehat f_\mu(\lambda)e_\lambda,\qquad t>0 .
\]

\begin{theorem}[Variation and convergence]\label{thm:var}
Let \(r>2\) and let \(\varphi\) satisfy \eqref{eq:profile}. Each of
\[
 V^r(S_nf:n\geq0),\qquad V^r(T_t^\varphi f:t>0)
\]
defines an operator \(\cV\) with
\begin{equation}\label{eq:varbounds}
 \norm{\cV f}_p\leq C_{p,r}\norm{f}_p\quad(1<p<\infty),
 \qquad \norm{\cV f}_{\wk}\leq C_r\norm{f}_1 .
\end{equation}
The same estimates hold for the respective maximal operators. Moreover,
\begin{equation}\label{eq:reconstruct}
 S_nf\longrightarrow f\quad(n\to\infty),\qquad
 T_t^\varphi f\longrightarrow f\quad(t\downarrow0)
\end{equation}
almost everywhere for every \(f\in L^1\), in \(L^p\) for every
\(f\in L^p\), \(1\leq p<\infty\), and uniformly for every \(f\in C(K)\).
For a bounded representative the convergence holds at each of its
continuity points. Constants for the smooth means may also depend on
\(A\) and \(\delta\).
\end{theorem}

The profiles \(e^{-u^\gamma}\) with \(\gamma>0\) include the heat and
Poisson means. For the quarter Cantor spectrum, a smooth cutoff also
recovers the level sums exactly. Although the approximations converge
uniformly on continuous functions, the following theorem shows that
their \(2\)-variation can be infinite.

\begin{theorem}[Sharpness]\label{thm:sharp}
For each even \(q\geq4\) there is a real \(f\in C(K)\) such that,
for every fixed sequence satisfying \eqref{eq:digits} and every fixed
profile satisfying \eqref{eq:profile},
\[
 V^2(S_nf:n\geq0)=V^2(T_t^\varphi f:t>0)=\infty
 \qquad\mu\text{-almost everywhere}.
\]
\end{theorem}

We first prove the kernel estimates and completeness in
Section~\ref{sec:kernel}. Section~\ref{sec:comparison} establishes
Theorem~\ref{thm:comparison} and \eqref{eq:lp}.
Section~\ref{sec:multiplier} gives the multiplier theorem.
Sections~\ref{sec:variation} and \ref{sec:reconstruction} establish the
variation estimates and reconstruction, respectively. Section~\ref{sec:sharp}
proves sharpness, and Section~\ref{sec:examples} gives examples.

\section{Localization of the Dirichlet kernels}\label{sec:kernel}

Consider two words of the same length whose first difference occurs at index \(k+1\).
Their frequency difference has the form \(q^k l\) with \(l\) odd.
Averaging the factor corresponding to \(\omega_{k+1}\) in
\eqref{eq:coding} gives
\[
 \int_K e_{q^kl}(x)\dd\mu(x)=0 .
\]
This proves distinctness of the frequencies, orthogonality and the
formula for \(B_j\). The leading digit and \eqref{eq:digits} give
\begin{equation}\label{eq:size}
 c_- q^j\leq|\lambda|\leq c_+ q^j\quad(\lambda\in B_j),
 \qquad c_-=\frac{2}{q-1},\qquad c_+=\frac{q(q-3)}{q-1}.
\end{equation}
Indeed, the lower digits contribute at most
\(\frac{(q-3)(q^j-1)}{q-1}\) in modulus. In particular every \(B_j\) lies
on just one side of zero.

The kernel of \(S_n\) is
\begin{equation}\label{eq:dir}
 D_n(x,y)=\sum_{\lambda\in\Lambda_n}e_\lambda(x-y)
   =\prod_{j=1}^n\bigl(1+e_{b_jq^{j-1}}(x-y)\bigr).
\end{equation}
It is Hermitian and has integral one in either variable.
Write \(D_0=1\).

\begin{proposition}[Kernel estimates]\label{prop:kernel}
There are \(C<\infty\) and \(0<\kappa<1\), depending only on \(q\),
such that
\begin{align}
 \sup_{x\in K}\int_K |D_n(x,y)|\dd\mu(y)&\leq C,
                                                     \label{eq:row}\\
 \sup_{x\in K}\int_{K\setminus I_k(x)}|D_n(x,y)|\dd\mu(y)
       &\leq C\kappa^{n-k}\qquad(0\leq k\leq n).       \label{eq:tail}
\end{align}
If \(y'\in I_k(y)\) and \(0\leq n\leq k\), then
\begin{equation}\label{eq:smooth}
 \int_K |D_n(x,y)-D_n(x,y')|\dd\mu(x)
       \leq Cq^{n-k}.
\end{equation}
All estimates hold with the variables interchanged.
\end{proposition}

\subsection{A contraction for the digit recursion}
Write \(x=\Pi(\omega)\), \(y=\Pi(\zeta)\) and introduce the signed tail
and its modulus
\[
 z_j=(q-1)\sum_{l>j}(\omega_l-\zeta_l)q^{j-l},\qquad u_j=|z_j|\leq1.
\]
Let \(a_j=\frac{\pi |b_j|}{2(q-1)}\) and
\(a_*=\frac{\pi(q-3)}{2(q-1)}<\frac{\pi}{2}\).
The normalized factor
\(F_j(x,y)=\frac12\bigl(1+e_{b_jq^{j-1}}(x-y)\bigr)\) has modulus
\begin{equation}\label{eq:branches}
 |F_j(x,y)|=
 \begin{cases}
  \cos(a_j u_j),&\omega_j=\zeta_j,\\
  \sin(a_j u_j),&\omega_j\ne\zeta_j.
 \end{cases}
\end{equation}
In fact the digits preceding \(j\) contribute even integers to
\(\sum_l(\omega_l-\zeta_l)q^{j-l}\). At a mismatch the current digit
contributes an odd multiple of \(\frac{\pi}{2}\) to the cosine phase.

Fix \(\omega\) and sum over \(\zeta_j\) with all later digits fixed.
The two possible values of \(z_{j-1}\) are
\(\frac{z_j}{q}\) and \(\frac{z_j+(2\omega_j-1)(q-1)}q\). Thus the
operator acting on functions of the signed tail is
\begin{equation}\label{eq:transfer}
 L_jg(z)=\cos(a_j|z|)g\biggl(\frac zq\biggr)
       +\sin(a_j|z|)g\biggl(\frac{z+(2\omega_j-1)(q-1)}q\biggr).
\end{equation}
These operators are positive. Their order in a product matters, since
each \(L_j\) depends on \(b_j\) and \(\omega_j\).

\begin{lemma}\label{lem:contraction}
Let \(w(z)=\min\{\frac{\pi}{2}|z|,1\}\) for \(-1\leq z\leq1\). Then
\[
 L_jw\leq \kappa w,\qquad L_j\one\leq\one+w,
\]
where one can take
\begin{equation}\label{eq:kappa}
 \kappa=\max\biggl\{
   \frac1q+\frac{q-3}{q-1},\
   \sin a_*+\frac{\pi}{2q}\cos a_*
 \biggr\}<1.
\end{equation}
\end{lemma}

\begin{proof}
Put \(u=|z|\) and \(c=\frac{\pi}{2}\). Since \(w\bigl(\frac zq\bigr)=\frac{cu}{q}\) and the
other value of \(w\) is at most one,
\[
 L_j w(z)\leq \frac{cu}{q}\cos(a_j u)+\sin(a_j u).
\]
For \(cu\leq1\) this is at most
\(\bigl(\frac1q+\frac{a_*}{c}\bigr)w(z)\). For \(cu\geq1\) we have
\(w(z)=1\) and the preceding bound is at most
\(g(a_ju)\), where \(g(v)=\sin v+\frac cq\cos v\).
To see that \(g\) is increasing on \([0,a_*]\) and \(g(a_*)<1\), note that
\begin{equation}\label{eq:angle}
 \frac cq
 <\tan\frac{\pi}{2(q-1)}
 =\frac{1-\sin a_*}{\cos a_*}
 =\frac{\cos a_*}{1+\sin a_*}
 <\cot a_* .
\end{equation}
The first term in \eqref{eq:kappa} is also strictly less than one.
Finally \(\sin(a_j u)\leq w(z)\), which gives the estimate for \(L_j\one\).
\end{proof}

\subsection{Mass away from a cylinder}
For \(1\leq h\leq n\), successive summation over
\(\zeta_h,\ldots,\zeta_n\) in this order gives
\begin{equation}\label{eq:recursion}
 \sum_{\zeta_h,\ldots,\zeta_n}\ \prod_{j=h}^n |F_j(x,y)|
       =(L_n\cdots L_h\one)(z_n).
\end{equation}
All digits of \(\zeta\) after \(n\) are fixed in \eqref{eq:recursion}.
Earlier digits do not affect the factors in the product. The factors
\(2^{-n}\) from the cylinder masses cancel the \(2^n\) in
\(|D_n|=2^n\prod_{j=1}^n|F_j|\) when \(h=1\).
Positivity and Lemma~\ref{lem:contraction} imply
\[
 L_n\cdots L_h\one
 \leq \one+\sum_{l=0}^{n-h}\kappa^l w
 \leq 1+\frac{1}{1-\kappa}.
\]
This bound holds on every consecutive range of indices and for every
fixed tail. Integrating over the tail proves \eqref{eq:row}.

To prove \eqref{eq:tail}, suppose the first mismatch occurs at \(j\leq k\).
The \(j-1\) earlier digits of \(\zeta\) are prescribed, and their factors
have modulus at most one. The digit \(\zeta_j\) is prescribed as well,
and its factor is at most \(w(z_j)\). Summing over the remaining digits
through \(n\) gives at most
\[
 (L_n\cdots L_{j+1}w)(z_n)\leq\kappa^{n-j}.
\]
An empty product here denotes the identity. Summation over \(1\leq j\leq k\)
gives the bound \(\frac{\kappa^{n-k}}{1-\kappa}\), uniformly in the tail.
This is the desired localization.

\subsection{Regularity in the input variable}
For \(y'\in I_k(y)\) and \(j\leq n\leq k\),
\[
 |F_j(x,y)-F_j(x,y')|
 \leq \pi |b_j|q^{j-1}|y-y'|\leq C_q q^{j-k}.
\]
Telescope the difference of the two products in \eqref{eq:dir}.
After taking absolute values, the term corresponding to \(j\) is at most
\[
 C_q q^{j-k} 2^n
 \prod_{l<j}|F_l(x,y)|\prod_{l=j+1}^{n}|F_l(x,y')|.
\]
To integrate this expression, fix the tail of \(x\) after \(n\) and
sum first over its digits \(1,\ldots,j-1\). Formula
\eqref{eq:recursion}, now with the roles of \(x,y\) interchanged,
bounds this sum independently of the digits from \(j\) onward.
The second product does not depend on the first \(j\) digits.
Summing over the two choices at \(j\) and applying the same estimate
on \(j+1,\ldots,n\) bounds the integral of the displayed term by \(C_q q^{j-k}\).
Summing the geometric series proves \eqref{eq:smooth}. Hermitian symmetry
finishes the proof of Proposition~\ref{prop:kernel}.

\begin{corollary}\label{cor:basis}
For every \(f\in C(K)\), we have \(\norm{S_nf-f}_\infty\to0\).
In particular, the exponentials in \eqref{eq:spectrum} are complete.
\end{corollary}
\begin{proof}
Write \(\osc_k f=\sup_x\sup_{y\in I_k(x)}|f(y)-f(x)|\). Since the
kernel has integral one, \eqref{eq:row} and \eqref{eq:tail} give
\[
 \norm{S_nf-f}_\infty
 \leq C\osc_k f+2C\kappa^{n-k}\norm{f}_\infty\qquad(n\geq k).
\]
First let \(n\to\infty\), then let \(k\to\infty\). The uniform density
of the finite exponential sums in \(C(K)\) implies their density in
\(L^2(\mu)\).
\end{proof}

\section{Comparison with the cylinder martingale}\label{sec:comparison}

For \(k\geq1\) set \(d_k=\E_k-\E_{k-1}\), and put \(d_0=\E_0\).
The projections \(d_k\) are mutually orthogonal in \(L^2\) and
\(\sum_{k\geq0}d_k f=f\) in \(L^2\), since the cylinders generate the
Borel \(\sigma\)-algebra of \(K\). Put \(R_n=S_n-\E_n\).

\begin{lemma}[Separation of scales]\label{lem:almost}
There exists \(0<\theta<1\) depending only on \(q\) such that
\begin{equation}\label{eq:almost}
 \norm{R_n d_k f}_2\leq C\theta^{|n-k|}\norm{d_k f}_2
 \qquad(n,k\geq0).
\end{equation}
\end{lemma}
\begin{proof}
The term \(k=0\) vanishes. Put \(g=d_kf\) for \(k\geq1\).
If \(n\geq k\), then \(\E_ng=g\) and \(g\) is constant on level \(k\)
cylinders. Consequently
\[
 R_ng(x)=\int_{K\setminus I_k(x)}
 D_n(x,y)\bigl(g(y)-g(x)\bigr)\dd\mu(y).
\]
The restricted kernel has row and column integrals in absolute value
at most \(C\kappa^{n-k}\) by \eqref{eq:tail}. The Schur test for the
term containing \(g(y)\) and the row bound for the other term give
\(\norm{R_ng}_2\leq 2C\kappa^{n-k}\norm{g}_2\).

If \(n<k\), then \(R_ng=S_n(I-\E_{k-1})g\). This last operator has kernel
\[
 A_{n,k}(x,y)=D_n(x,y)
   -2^{k-1}\int_{I_{k-1}(y)}D_n(x,z)\dd\mu(z).
\]
Its column integrals in absolute value are bounded by \(Cq^{n-k+1}\)
by \eqref{eq:smooth}. Its absolute row integrals are bounded by \(2C\)
by \eqref{eq:row} and preservation of the integral under conditional
expectation. The Schur test gives a bound \(C_q q^{\frac{n-k}{2}}\) on \(L^2\).
This proves \eqref{eq:almost} with \(\theta=\max\{\kappa,q^{-\frac12}\}\).
\end{proof}

By \eqref{eq:almost} and Young's convolution inequality on \(\Z\),
\begin{align}
 \norm{\cD f}_2^2
 &=\sum_{n\geq0}\norm{R_n f}_2^2
 \leq C\sum_{n\geq0}
       \biggl(\sum_{k\geq0}\theta^{|n-k|}\norm{d_kf}_2\biggr)^2
 \notag\\
 &\leq C'\sum_{k\geq0}\norm{d_k f}_2^2=C'\norm{f}_2^2 .
 \label{eq:L2comparison}
\end{align}

\subsection{An integral regularity criterion}
We record the precise form of the Calder\'on--Zygmund argument needed
below. All Hilbert spaces may be taken to be separable. The constants
in the following lemma are independent of their dimensions.

\begin{lemma}\label{lem:CZ}
Let \(U\) be a linear operator from \(L^2(K;H_1)\) to \(L^2(K;H_2)\) with norm at most
one, and suppose it is represented by a bounded operator-valued kernel
\(A(x,y):H_1\to H_2\). Assume that for each cylinder \(I\) and
\(y,y'\in I\),
\begin{equation}\label{eq:horm}
 \int_{K\setminus I}\norm{A(x,y)-A(x,y')}_{H_1\to H_2}\dd\mu(x)\leq C_0 .
\end{equation}
Then \(U\) is of weak type \((1,1)\) and bounded on \(L^p\) for
\(1<p\leq2\). If the adjoint kernel \(A(y,x)^*\) satisfies the same
condition, the strong bounds hold for \(1<p<\infty\). The estimates
depend only on \(p\) and \(C_0\).
\end{lemma}
\begin{proof}
For \(f\in L^1(K;H_1)\) and \(u\geq\norm{f}_1\), \(u>0\), take the
maximal cylinders \(I\) on which the average of \(\norm f_{H_1}\)
exceeds \(u\). They are disjoint, and the union \(O\) has measure at
most \(\frac{\norm{f}_1}{u}\). Each selected cylinder has exactly half the mass
of its parent, so its average is at most \(2u\). Set
\(b_I=(f-f_I)\one_I\), where \(f_I\) is the vector average, and
\(g=f-\sum_I b_I\). Differentiation along the cylinders gives
\[
 \norm{g}_\infty\leq2u,\quad \norm{g}_1\leq\norm{f}_1,\quad
 \sum_I\norm{b_I}_1\leq2\norm{f}_1,\quad\int_I b_I\dd\mu=0.
\]
The \(L^2\) estimate bounds \(\mu\{\norm{Ug}>u\}\) by
\(\frac{2\norm{f}_1}{u}\). Subtracting \(A(x,y_I)\) for a fixed \(y_I\in I\)
and using \eqref{eq:horm} yields
\[
 \int_{K\setminus O}\sum_I\norm{Ub_I(x)}_{H_2}\dd\mu(x)
 \leq C_0\sum_I\norm{b_I}_1.
\]
This gives the weak bound. For \(u<\norm{f}_1\) the probability bound
suffices. Interpolation gives the strong estimates up to \(2\), and
duality applied to \(U^*\) gives the remaining range.
\end{proof}

\subsection{The comparison estimate and the square function}
Write \(E_n(x,y)=2^n\one_{I_n(x)}(y)\) for the kernel of \(\E_n\).
For \(I=I_k(y)\), \(y'\in I\), the difference
\(E_n(x,y)-E_n(x,y')\) vanishes for \(x\notin I\) at every \(n\).
Indeed the two kernels agree at the coarser levels, and both vanish
outside \(I\) at the finer levels. We also have
\begin{align}
 &\sum_{n\geq0}\int_{K\setminus I}|D_n(x,y)-D_n(x,y')|\dd\mu(x)
 \notag\\
 &\hspace{20mm}\leq C\sum_{n<k}q^{n-k}
             +2C\sum_{n\geq k}\kappa^{n-k}\leq C_q .
 \label{eq:Dregular}
\end{align}
Here the first sum uses \eqref{eq:smooth} and the second uses
\eqref{eq:tail}. The same estimate holds in the other variable.

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Completeness follows from Corollary~\ref{cor:basis}. For the operator
\(f\mapsto(R_nf)_{0\leq n\leq N}\), estimate \eqref{eq:L2comparison}
gives an \(L^2\) bound independent of \(N\). The Euclidean norm of a
vector is bounded by the sum of its absolute coordinates, so
\eqref{eq:Dregular} gives \eqref{eq:horm} for this operator and its
adjoint. Apply Lemma~\ref{lem:CZ} after division by the \(L^2\) bound,
and let \(N\to\infty\) by monotone convergence.
\end{proof}

\begin{proof}[Proof of \eqref{eq:lp}]
The martingale square function \(G_{\rm m}f=
\bigl(\sum_{k\geq0}|d_k f|^2\bigr)^{\frac12}\) is bounded on
\(L^p\) for \(1<p<\infty\) and of weak type \((1,1)\).
For completeness, its finite vector truncations have \(L^2\) norm at
most one by orthogonality and satisfy \eqref{eq:horm} in both variables
with zero on the right, by the observation about \(E_n\) above.
Lemma~\ref{lem:CZ} gives the assertion.

Let \(G_{\rm F}f\) denote the square function in \eqref{eq:lp}. Since
\(P_jf=d_{j+1}f+R_{j+1}f-R_jf\), we have
\begin{equation}\label{eq:Gbound}
 G_{\rm F}f\leq G_{\rm m}f+2\cD f .
\end{equation}
This proves the upper and weak bounds. For finite exponential sums
\(f,g\), orthogonality and Cauchy--Schwarz give
\[
 |\ip fg|
 =\biggl|\ip{S_0f}{S_0g}+\sum_{j\geq0}\ip{P_jf}{P_jg}\biggr|
 \leq\int_K G_{\rm F}f\,G_{\rm F}g\dd\mu
 \leq C_{p',q}\norm{G_{\rm F}f}_p\norm g_{p'},
\]
where \(\frac1p+\frac1{p'}=1\). Density and duality give the reverse
inequality, completing the proof of \eqref{eq:lp}.
\end{proof}

\section{Multipliers on frequency blocks}\label{sec:multiplier}

For a separable complex Hilbert space \(\HH\), replace the absolute
values of symbols in \eqref{eq:symnorm} by \(\HH\)-norms. Let
\(\cA_{\alpha,j}(m)\) denote the sum of the supremum norm on \(B_j\)
and the scaled H\"older seminorm on that block. Write
\[
 K_{j,m}(x,y)=\sum_{\lambda\in B_j} m(\lambda)e_\lambda(x-y).
\]
We first show that each block retains the spatial localization of
a level sum. The cost of prescribing the \(h\) highest free digits is
at most \(2^h\), while the H\"older condition gains \(q^{-h\alpha}\).
This gives the sufficient condition \(\alpha>s_q\).

\begin{lemma}[One block]\label{lem:block}
Let \(s_q<\alpha\leq1\). There exist \(C<\infty\) and \(0<\rho<1\)
depending only on \(q,\alpha\) such that, with \(M_j=\cA_{\alpha,j}(m)\),
\begin{align}
 \int_K\norm{K_{j,m}(x,y)}_{\HH}\dd\mu(x)&\leq CM_j, \label{eq:brow}\\
 \int_{K\setminus I_k(y)}\norm{K_{j,m}(x,y)}_{\HH}\dd\mu(x)
    &\leq CM_j\rho^{j-k}\quad(0\leq k\leq j).
    \label{eq:btail}
\end{align}
If \(y'\in I_k(y)\) and \(j<k\), then
\begin{equation}\label{eq:bsmooth}
 \int_K\norm{K_{j,m}(x,y)-K_{j,m}(x,y')}_{\HH}\dd\mu(x)
 \leq CM_jq^{j-k}.
\end{equation}
All three estimates also hold in the other variable.
\end{lemma}

\begin{proof}
Every \(\lambda\in B_j\) has a fixed leading digit \(b_{j+1}\) and
\(j\) free lower digits. For \(0\leq h\leq j\), let
\[
 \lambda^{(h)}=b_{j+1}q^j+
     \sum_{l=j-h+1}^{j} b_lq^{l-1}\eps_l,\qquad
 A_{j,h}=\{\lambda^{(h)}:\lambda\in B_j\}.
\]
Thus \(\lambda^{(0)}=b_{j+1}q^j\), \(\lambda^{(j)}=\lambda\) and
\(\# A_{j,h}=2^h\). For \(\nu\in A_{j,h}\), \(h\geq1\), let
\(\nu^-\in A_{j,h-1}\) be the truncation obtained by setting the last
retained free digit to zero. Set
\[
 c_{h,\nu}=m(\nu)-m(\nu^-)\quad(h\geq1),\qquad
 c_{0,b_{j+1}q^j}=m(b_{j+1}q^j).
\]
All these evaluations are in \(B_j\). As
\(|\nu-\nu^-|\leq(q-3)q^{j-h}\), we have
\begin{equation}\label{eq:coeff}
 \sum_{\nu\in A_{j,h}}\norm{c_{h,\nu}}_{\HH}
 \leq C_q M_j\beta^h,\qquad \beta=2q^{-\alpha}<1 .
\end{equation}
The equality
\(m(\lambda)=\sum_{h=0}^j c_{h,\lambda^{(h)}}\)
gives the exact decomposition
\begin{equation}\label{eq:blockidentity}
 K_{j,m}(x,y)=\sum_{h=0}^j\ \sum_{\nu\in A_{j,h}}
     c_{h,\nu}\,e_\nu(x-y)D_{j-h}(x,y).
\end{equation}
Indeed, for each fixed \(\nu\), the remaining \(j-h\) digits run
through \(\Lambda_{j-h}\). Combining \eqref{eq:coeff} with
\eqref{eq:row} proves \eqref{eq:brow}.

For \(j\geq k\) use \eqref{eq:tail} when \(h\leq j-k\) and
\eqref{eq:row} otherwise. The left side of \eqref{eq:btail} is at most
\[
 CM_j\biggl(\sum_{h=0}^{j-k}\beta^h\kappa^{j-k-h}
          +\sum_{h>j-k}\beta^h\biggr)
 \leq C_{\rho}M_j\rho^{j-k},
\]
where \(\max\{\beta,\kappa\}<\rho<1\). To prove \eqref{eq:bsmooth},
use \(|\nu|\leq c_+ q^j\) and \(y'\in I_k(y)\) to obtain
\[
 |e_\nu(x-y)-e_\nu(x-y')|\leq C_q q^{j-k}.
\]
For each modulated kernel in \eqref{eq:blockidentity}, the integrated
difference is bounded by \(C(q^{j-k}+q^{j-h-k})\) by \eqref{eq:row}
and \eqref{eq:smooth}. Sum with \eqref{eq:coeff}. Interchanging \(x,y\)
conjugates the scalar factors in \eqref{eq:blockidentity}, leaving all
bounds unchanged.
\end{proof}

\begin{proposition}[Multipliers with values in a Hilbert space]\label{prop:vector}
If \(s_q<\alpha\leq1\), \(m:\Lambda\to\HH\), and \(\cA_\alpha(m)<\infty\),
then \eqref{eq:mult} holds with the pointwise \(\HH\)-norm of \(M_m f\)
on the left.
\end{proposition}
\begin{proof}
Normalize \(\cA_\alpha(m)\leq1\) and truncate to \(\Lambda_N\).
The resulting operator \(U_N\) has kernel
\(m(0)+\sum_{0\leq j<N}K_{j,m}\) and satisfies
\[
 \norm{U_N f}_{L^2(\mu;\HH)}^2=
 \sum_{\lambda\in\Lambda_N}\norm{m(\lambda)}_{\HH}^2
             |\widehat f_\mu(\lambda)|^2\leq\norm f_2^2.
\]
For \(I=I_k(y)\) and \(y'\in I\), the part of \eqref{eq:horm} from
\(j<k\) is at most \(C\sum_{j<k}q^{j-k}\) by \eqref{eq:bsmooth}.
The remaining part is at most \(2C\sum_{j\geq k}\rho^{j-k}\)
by \eqref{eq:btail}. The adjoint estimate follows from the same
bounds in the other variable. Lemma~\ref{lem:CZ} applies uniformly in \(N\).

On finite exponential sums the truncations stabilize. These sums
are dense in all \(L^p\), \(1\leq p<\infty\), by
Corollary~\ref{cor:basis}. The strong bounds therefore give convergence
in \(L^p(\mu;\HH)\) for \(1<p<\infty\). For \(f\in L^1\), approximation
by the same sums and the uniform weak bound make \(U_Nf\) Cauchy in
measure. Passing to an almost everywhere convergent subsequence gives
the stated weak bound for its limit. This definition agrees with the
strong extension on their common domain.
\end{proof}

The scalar case of Proposition~\ref{prop:vector} proves the multiplier
part of Theorem~\ref{thm:lp}. As a consequence, for any bounded complex
sequence \((a_j)_{j\geq0}\),
\begin{equation}\label{eq:unconditional}
 \biggl\|\sum_{j=0}^\infty a_jP_j f\biggr\|_p
 \leq C_{p,q}\sup_j|a_j|\,\norm f_p\qquad(1<p<\infty).
\end{equation}
In particular the block expansion is unconditional in \(L^p\). Indeed,
given a finite exponential approximation to \(f\), every signed sum
over blocks beyond its support is bounded by the approximation error
times \(C_{p,q}\). This assertion concerns the blocks as units.

\section{Variation on discrete and continuous scales}\label{sec:variation}

Extend \(S_n\) and \(\E_n\) to \(n<0\) by setting both equal to \(\E_0\).
For \(t>0\) abbreviate \(T_t=T_t^\varphi\). By \eqref{eq:size},
\(\#B_j=2^j\) and \eqref{eq:profile}, the series defining \(T_tf\)
converges absolutely and uniformly in \(x\) on compact time intervals
in \((0,\infty)\) for every \(f\in L^1\). The same holds for
\(t\partial_t T_tf\). Indeed, on such intervals, the contribution of
a sufficiently high block to either series is bounded by
\(C 2^j q^{-j}\norm{f}_1\). Thus the paths are continuously
differentiable and the variation may be taken over rational times.

\subsection{Comparison at all scales}
The next estimate measures the distance of the smooth means from the
martingale at the times \(q^{-n}\), together with their oscillation
between these times.

\begin{proposition}\label{prop:combined}
Under \eqref{eq:profile} define
\begin{equation}\label{eq:Gfull}
 \cG_\varphi f=
 \biggl(\sum_{n\in\Z}|T_{q^{-n}}f-\E_nf|^2
  +\int_0^\infty|t\partial_t T_tf|^2\frac{dt}{t}\biggr)^{\frac12}.
\end{equation}
Then \(\norm{\cG_\varphi f}_p\leq C_p\norm f_p\) for \(1<p<\infty\)
and \(\norm{\cG_\varphi f}_{\wk}\leq C\norm f_1\).
\end{proposition}

\begin{proof}
Set \(\psi(u)=u\varphi'(u)\) for \(u>0\) and \(\psi(0)=0\).
With \(W(u)=\min\{u^\delta,u^{-1}\}\) for \(u>0\), we have
\begin{equation}\label{eq:psi}
 |\psi(u)|+|u\psi'(u)|\leq 3A W(u).
\end{equation}
Consider the Hilbert space and symbol
\begin{align*}
 \HH&=\ell^2(\Z)\oplus L^2\bigl((0,\infty),\tfrac{dt}{t}\bigr),\\
 m(\lambda)&=
 \biggl(\bigl(\varphi(q^{-n}|\lambda|)
                 -\one_{\Lambda_n}(\lambda)\bigr)_{n\in\Z},
        \ \bigl(\psi(t|\lambda|)\bigr)_{t>0}\biggr),
\end{align*}
where \(\Lambda_n=\{0\}\) for \(n<0\). Thus \(m(0)=0\).
For \(\lambda\in B_j\) the indicator equals \(\one_{\{n>j\}}\).
Put \(v=q^{-j}|\lambda|\), so \(c_-\leq v\leq c_+\). For all
\(v\in[c_-,c_+]\) and \(\epsilon=\min\{1,\delta\}\),
\begin{equation}
 |\varphi(q^{j-n}v)-\one_{\{n>j\}}|
      +|\psi(q^{j-n}v)|
 \leq C q^{-\epsilon|n-j|}.                     \label{eq:griddecay}
\end{equation}
This follows by applying the two bounds in \eqref{eq:profile} on the
two sides of \(n=j\), enlarging the constant for the bounded number
of indices for which \(q^{j-n}v\) crosses one. The derivative of the
first component with respect to \(v\) is
\(\frac{\psi(q^{j-n}v)}{v}\). Hence its \(\ell^2\)-norm and the
\(\ell^2\)-norm of its derivative are uniformly bounded.

For the second component a change of variables gives
\[
 \int_0^\infty\bigl(|\psi(tq^jv)|^2+
       |v\partial_v\psi(tq^jv)|^2\bigr)\frac{dt}{t}
 =\int_0^\infty\bigl(|\psi(u)|^2+|u\psi'(u)|^2\bigr)\frac{du}{u}<\infty
\]
by \eqref{eq:psi}. Integrating the derivatives along the interval
between \(v=q^{-j}|\lambda|\) and \(v'=q^{-j}|\lambda'|\) proves
\(\norm{m(\lambda)-m(\lambda')}_{\HH}
\leq Cq^{-j}|\lambda-\lambda'|\) on \(B_j\).
Thus \(\cA_1(m)\leq C\).

Proposition~\ref{prop:vector} now bounds \eqref{eq:Gfull} with
\(\E_n\) replaced by \(S_n\). To identify the weak extension for
\(L^1\) data, truncate to \(\Lambda_N\) and take a subsequence
converging almost everywhere in \(\HH\). Each discrete coordinate
converges to its stated value. On every compact time interval inside
\((0,\infty)\), the derivative series converges uniformly, identifying
the continuous component as well. Finally use the triangle inequality
in \(\HH\) and Theorem~\ref{thm:comparison}.
\end{proof}

\subsection{Long and short variations}
We give the deterministic estimates used to pass from squares to
variations. For any sequence \(a_n\) and \(r\geq2\),
\begin{equation}\label{eq:variationerror}
 V^r(a_n:n\in\Z)\leq 2\biggl(\sum_{n\in\Z}|a_n|^2\biggr)^{\frac12}.
\end{equation}
Indeed, every selected term occurs at most twice as an endpoint,
and the \(\ell^r\)-norm is bounded by the \(\ell^2\)-norm.
For a continuously differentiable path \(F\) on \((0,\infty)\),
\begin{equation}\label{eq:shortlong}
 V^r(F(t):t>0)
 \leq V^r(F(q^{-n}):n\in\Z)
      +C_q\biggl(\int_0^\infty |tF'(t)|^2\frac{dt}{t}\biggr)^{\frac12}.
\end{equation}
To verify this, use the intervals \(J_n=[q^{-n},q^{-n+1})\) and the
step function \(F_0(t)=F(q^{-n})\) on \(J_n\). Its variation is the
first term on the right, since reversing the order preserves variation.
On each \(J_n\) the function \(F-F_0\) has supremum and total variation
bounded by \(a_n=\int_{J_n}|F'(t)|\dd t\).
In a finite increasing string, increments internal to \(J_n\)
contribute at most \(a_n^r\) to the sum of \(r\)-th powers. Among increments crossing between intervals, at most one starts
and at most one ends in any given \(J_n\). The vectors of starting
and ending values of \(F-F_0\) each have \(\ell^r\)-norm at most
\(\norm{(a_n)}_{\ell^r}\). By the triangle inequality,
\(V^r(F-F_0)\leq 3\norm{(a_n)}_{\ell^2}\).
Cauchy--Schwarz on each interval gives
\(a_n^2\leq(\log q)\int_{J_n}|tF'(t)|^2\frac{dt}{t}\), proving
\eqref{eq:shortlong}.

By L\'epingle's inequality \cite{Lep,ZK}, for \(r>2\),
\begin{equation}\label{eq:lep}
 \norm{V^r(\E_nf:n\in\Z)}_p\leq C_{p,r}\norm f_p
 \qquad(1<p<\infty).
\end{equation}
We also need its weak \(L^1\) version in the present filtration.
Use the decomposition \(f=g+\sum_I b_I\) in the proof of
Lemma~\ref{lem:CZ}. Outside \(O\), all conditional expectations of
each \(b_I\) vanish by cancellation on the coarser cylinders and by
support on the finer ones. The \(p=2\) case of \eqref{eq:lep} gives
\[
 \mu\{V^r(\E_nf)>u\}
 \leq \mu(O)+u^{-2}C_{2,r}^2\norm g_2^2
 \leq C_r\frac{\norm f_1}{u}.
\]

\begin{proof}[Proof of \eqref{eq:varbounds} and the maximal bounds]
For the level sums, \eqref{eq:variationerror} gives
\[
 V^r(S_nf)\leq V^r(\E_nf)+2\cD f .
\]
For the continuous means, \eqref{eq:shortlong} followed by
\eqref{eq:variationerror} at the grid times yields
\[
 V^r(T_tf:t>0)\leq V^r(\E_nf)+C_q\cG_\varphi f .
\]
Apply Theorem~\ref{thm:comparison}, Proposition~\ref{prop:combined}
and the two martingale bounds. For the maximal estimates, use
\(S_0f=\E_0f\) and \(T_tf\to\E_0f\) as \(t\to\infty\). The latter
convergence is uniform for \(f\in L^1\), by \eqref{eq:size} and
\(\sum_{j\geq0}2^j q^{-j}<\infty\). Each maximal function is thus
at most \(|\E_0f|\) plus the corresponding variation.
\end{proof}

\section{Reconstruction in norm and at continuity points}\label{sec:reconstruction}

The weak estimate for the maximal operator suffices for almost everywhere
convergence by density. Norm convergence at \(p=1\) requires a separate
bound. We obtain it by comparing the kernel of \(T_t\) to \(D_n\) at
the spatial scale corresponding to \(t\).

\begin{proposition}\label{prop:reconstruction}
Let \(H_t(x,y)=\sum_{\lambda\in\Lambda}
\varphi(t|\lambda|)e_\lambda(x-y)\).
Under \eqref{eq:profile},
\begin{equation}\label{eq:absk}
 \sup_{t>0}\sup_{x\in K}\int_K|H_t(x,y)|\dd\mu(y)\leq C.
\end{equation}
There is \(0<\xi<1\) such that, whenever \(q^{-n-1}<t\leq q^{-n}\)
and \(0\leq k\leq n\),
\begin{equation}\label{eq:abskoff}
 \sup_{x\in K}\int_{K\setminus I_k(x)}|H_t(x,y)|\dd\mu(y)
       \leq C\xi^{n-k}.
\end{equation}
Both estimates hold with \(x,y\) interchanged.
\end{proposition}

\begin{proof}
Choose \(n\in\Z\) by \(q^{-n-1}<t\leq q^{-n}\), and define
\(m_t(\lambda)=\varphi(t|\lambda|)-\one_{\Lambda_n}(\lambda)\).
Then \(m_t(0)=0\), and
\begin{equation}\label{eq:Ht}
 H_t=D_{\max\{0,n\}}+\sum_{j\geq0} K_{j,m_t}.
\end{equation}
For \(v\in[c_-,c_+]\) and \(\epsilon=\min\{1,\delta\}\),
\[
 |\varphi(tq^jv)-\one_{\{n>j\}}|
    +|\partial_v\varphi(tq^jv)|
       \leq Cq^{-\epsilon|n-j|}.
\]
Indeed \(tq^n\) lies between \(q^{-1}\) and \(1\), so this is
\eqref{eq:griddecay} with \(v\) in the enlarged compact interval
\(\bigl[\frac{c_-}{q},c_+\bigr]\), together with the chain rule.
The mean value estimate in \(v\) gives
\(\cA_{1,j}(m_t)\leq Cq^{-\epsilon|n-j|}\).
Consequently \eqref{eq:row}, \eqref{eq:brow} and summation over \(j\)
give \eqref{eq:absk}, even for negative \(n\).

For \(0\leq k\leq n\) use \eqref{eq:tail} for the first term of
\eqref{eq:Ht}, \eqref{eq:brow} for \(j<k\) and \eqref{eq:btail}
for \(j\geq k\). The left side of \eqref{eq:abskoff} is bounded by
\[
 C\biggl(\kappa^{n-k}+\sum_{0\leq j<k} q^{-\epsilon(n-j)}
    +\sum_{j\geq k}q^{-\epsilon|n-j|}\rho^{j-k}\biggr).
\]
Splitting the last sum at \(n\) proves the claim for any
\(\max\{\kappa,q^{-\epsilon},\rho\}<\xi<1\).
The argument uses the two forms of Lemma~\ref{lem:block}, so it also
bounds the column integrals for complex profiles.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:var}]
Both kernels have integral one by orthogonality and \(\varphi(0)=1\).
For \(U=S_n\) or \(U=T_t\) with \(q^{-n-1}<t\leq q^{-n}\), the two
localization estimates imply, for \(0\leq k\leq n\),
\begin{equation}\label{eq:point}
 |Uf(x)-f(x)|\leq C\sup_{y\in I_k(x)}|f(y)-f(x)|
                    +C\xi^{n-k}\sup_{y\in K}|f(y)|
\end{equation}
for any bounded representative. Fix \(k\), let \(n\to\infty\), and
then let \(k\to\infty\). This gives convergence at every continuity
point and uniform convergence on \(C(K)\).

The row and column estimates yield uniform bounds on \(L^\infty\) and
\(L^1\), respectively. Interpolation and the density of \(C(K)\) in
\(L^p\), \(1\leq p<\infty\), give convergence in norm, including \(p=1\).
Finally, for \(f\in L^1\), \(g\in C(K)\) and either family, the upper
limit of \(|Uf-f|\) is bounded by \(U_*(f-g)+|f-g|\).
For \(u>0\) the set where this exceeds \(u\) has measure at most
\(\frac{C\norm{f-g}_1}{u}\). Approximation proves the almost everywhere
assertion.
\end{proof}

\section{Sharpness of the variation exponent}\label{sec:sharp}

We show that the restriction \(r>2\) in Theorem~\ref{thm:var} is sharp
even for continuous functions. The key is that an error sequence in
\(\ell^2\) has finite \(2\)-variation. It suffices to construct a
continuous function whose cylinder martingale has infinite
\(2\)-variation almost everywhere.

\begin{lemma}\label{lem:random}
Let \(\epsilon_1,\epsilon_2,\ldots\) be independent symmetric
signs. Put \(W_k^{(N)}=N^{-\frac12}\sum_{l=1}^k\epsilon_l\) for
\(0\leq k\leq N\). For every \(B>0\) and \(\eta>0\) there is an \(N\)
such that
\[
 \mathbb P\bigl\{ V^2(W_k^{(N)}:0\leq k\leq N)>B\bigr\}>1-\eta .
\]
\end{lemma}

The lemma follows from the more precise probabilistic asymptotics
in Qian \cite{Qian}. We give a short proof of the form needed here.

\begin{proof}
First use independent standard Gaussian increments and write \(Z_k\)
for their partial sums, with \(Z_0=0\). Set
\[
 X_m=2^{-m}V^2(Z_k:0\leq k\leq2^m)^2,\qquad A_m=\mathbb E X_m .
\]
These random variables have finite expectation. Any maximizing partition
can be taken to contain both endpoints. Concatenating partitions on
disjoint consecutive subintervals shows that for \(m\geq l\),
\[
 X_m\geq 2^{l-m}\sum_{i=1}^{2^{m-l}} X_l^{(i)},
\]
where the terms come from the consecutive blocks of length \(2^l\)
and are independent copies of \(X_l\). Hence \(A_m\) is nondecreasing.
If \(A_m\to A<\infty\), the weak law of large numbers for fixed \(l\)
gives \(\mathbb P\{X_m<A-\eta\}\to0\) for every \(\eta>0\), by first
choosing \(l\) with \(A_l>A-\eta\). As \(0\leq(A-X_m)_+\leq A\),
we obtain \(\mathbb E(A-X_m)_+\to0\). The convergence of the expectations
then implies \(\mathbb E|X_m-A|\to0\). This contradicts
\(X_m\geq2^{-m}|Z_{2^m}|^2\), whose right side has the same unbounded
distribution for every \(m\). Thus \(A_m\to\infty\), and the same
block argument gives \(X_m\to\infty\) in probability.

Choose \(m\) with \(\mathbb P\{X_m>B^2\}>1-\eta\).
For \(N=2^m L\) the vector
\((W_{iL}^{(N)})_{i=0}^{2^m}\) converges in law as \(L\to\infty\)
to \((2^{-\frac m2}Z_i)_{i=0}^{2^m}\) by the central limit theorem
on the independent blocks. Variation of a finite vector is a continuous
function of its coordinates. Apply convergence in law to the open
set where the variation exceeds \(B\), and observe that the full
variation dominates the one on the selected grid.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
Use the independent signs \(\epsilon_j=2\omega_j-1\) on the digit space
in \eqref{eq:coding}. Choose consecutive disjoint blocks of lengths \(N_l\),
\(l\geq1\), starting with the first digit. Let \(s_0=0\) and
\(s_l=N_1+\cdots+N_l\). On block \(l\) put
\[
 W_{l,k}=N_l^{-\frac12}\sum_{i=1}^k\epsilon_{s_{l-1}+i},
 \qquad 0\leq k\leq N_l.
\]
By Lemma~\ref{lem:random} we may arrange that
\(\mathbb P\{V^2(W_{l,k}:0\leq k\leq N_l)\leq8^l\}<2^{-l}\).
Stop the walk at its first visit to \(\{|x|\geq2^l\}\) or at \(N_l\),
whichever comes first. Denote the stopped walk by \(Y_{l,k}\).
The maximal inequality for the nonnegative submartingale \(|W_{l,k}|^2\)
gives
\[
 \mathbb P\bigl\{\max_{k\leq N_l}|W_{l,k}|\geq2^l\bigr\}
 \leq 4^{-l}\mathbb E|W_{l,N_l}|^2=4^{-l}.
\]
Thus almost surely, by Borel--Cantelli, the stopped walk has
\(2\)-variation greater than \(8^l\) for all sufficiently large \(l\).

Each terminal value \(Y_{l,N_l}\) is centered, depends on finitely many
digits and has modulus at most \(2^l+1\). Consequently
\begin{equation}\label{eq:counter}
 f(\Pi(\omega))=\sum_{l\geq1}4^{-l}Y_{l,N_l}(\omega)
\end{equation}
is a uniformly convergent series of continuous functions on \(K\).
The martingale property of the stopped walks and independence of future
blocks give
\[
 \E_{s_{l-1}+k}f=\sum_{i<l}4^{-i}Y_{i,N_i}+4^{-l}Y_{l,k}
 \qquad(0\leq k\leq N_l).
\]
Its variation within block \(l\) exceeds \(2^l\) eventually almost
surely. Therefore \(V^2(\E_nf:n\geq0)=\infty\) almost everywhere.

For each fixed digit sequence and profile, Theorem~\ref{thm:comparison}
and Proposition~\ref{prop:combined} show that both sequences
\((S_nf-\E_nf)_{n\geq0}\) and
\((T_{q^{-n}}^\varphi f-\E_nf)_{n\geq0}\) belong to \(\ell^2\) almost
everywhere. By \eqref{eq:variationerror} their \(2\)-variations are
finite. Subadditivity forces infinite \(2\)-variation for the two
Fourier approximations on the grid, and the continuous variation
dominates its restriction to the grid. The function in
\eqref{eq:counter} depends only on the spatial digits.
\end{proof}

\section{Examples and the range of the digit hypothesis}\label{sec:examples}

\subsection{The quarter Cantor measure}
Take \(q=4\) and \(b_j\in\{-1,1\}\). For every choice of signs we have
\[
 \max_{\lambda\in\Lambda_n}|\lambda|\leq\frac{4^n-1}{3},
 \qquad
 \min_{\lambda\in\Lambda\setminus\Lambda_n}|\lambda|
       \geq\frac{2\cdot4^n+1}{3}.
\]
Choose a smooth \(\varphi\) equal to one on \([0,\frac13]\) and zero on
\([\frac23,\infty)\). The gap gives the exact identity
\(T_{4^{-n}}^\varphi=S_n\). In this example \(s_q=\frac12\), so
Theorem~\ref{thm:lp} applies to any symbol of uniformly bounded
scaled H\"older norm of order \(\alpha>\frac12\) on the individual
blocks, with \(\alpha\leq1\).

\subsection{Fractional heat means}
For each \(\gamma>0\) the profile \(\varphi(u)=\exp(-u^\gamma)\)
satisfies \eqref{eq:profile} with \(\delta=\gamma\). The change
\(s=t^\gamma\) preserves the variation seminorm. Thus the family
\[
 H_s^{(\gamma)}f(x)=
  \sum_{\lambda\in\Lambda}e^{-s|\lambda|^\gamma}
        \widehat f_\mu(\lambda)e_\lambda(x),\qquad s>0,
\]
satisfies Theorem~\ref{thm:var}, in particular for the Poisson
and heat means \(\gamma=1,2\). The proof uses the location of the
frequencies and does not assume positivity of the kernels.

\subsection{Bochner--Riesz means}
For \(\beta>0\) let \(\Phi_\beta(u)=(1-u^2)_+^\beta\). If \(\beta>s_q\),
choose \(s_q<\alpha\leq\min\{\beta,1\}\). The functions
\(v\mapsto\Phi_\beta(sv)\) have uniformly bounded H\"older norms of
order \(\alpha\) on \([c_-,c_+]\) for \(s>0\). Indeed, they vanish for
\(s\geq c_-^{-1}\), and for smaller \(s\) this follows from the H\"older
regularity of \(u\mapsto u_+^\beta\) on bounded intervals. Applying
Theorem~\ref{thm:lp} with \(s=tq^j\) on \(B_j\) gives
\[
 \sup_{t>0}\norm{T_t^{\Phi_\beta}f}_p\leq C_{p,q,\beta}\norm f_p
 \qquad(1<p<\infty)
\]
and uniform weak type \((1,1)\) for the individual operators.
For \(\beta>2\), the profile also satisfies \eqref{eq:profile}, so the
maximal and variation estimates of Theorem~\ref{thm:var} apply.

\subsection{The bound on the frequency digits}
For \(q=8\), one may choose the digits independently from
\(\{\pm1,\pm3,\pm5\}\). For example, the constant choice \(b_j=5\)
gives \(a=\frac{5\pi}{14}\), for which
\(\sin a+\sin\bigl(\frac a8\bigr)>1\). The weight in Lemma~\ref{lem:contraction}
still gives \(\kappa<1\).

The strict inequality \(|b_j|<q-1\) is optimal as a uniform restriction
on the size of the odd digits if one requires completeness for every
sequence. Indeed, set \(b_j=q-1\) at all levels. For any finite word let
\(k\) be the number of consecutive ones starting at the lowest digit,
padding the word by zeros. Its frequency satisfies
\[
 \lambda=(q^k-1)+q^{k+1}m,\qquad
 \lambda+1=q^k(1+qm),\qquad m\in\Z .
\]
The last factor \(1+qm\) is odd. Hence \(e_{-1}\) is orthogonal to the
entire system by the computation at the start of
Section~\ref{sec:kernel}. This example concerns a bound valid for
all sequences. It gives no necessity criterion for an individual
spectrum.

\end{document}